%% file: main.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs,array,url}
\usepackage[hidelinks,pdfauthor={Li Haoye},pdftitle={Hurwitz non-generation of split groups of type E6 in characteristic seven}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\bS}{\mathbf S}
\newcommand{\bD}{\mathbf D}
\newcommand{\bL}{\mathbf L}
\newcommand{\bQ}{\mathbf Q}
\newcommand{\bU}{\mathbf U}

\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\cT}{\mathcal T}

\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\F}{\mathbb F}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Ind}{\operatorname{Ind}}

\allowdisplaybreaks
\begin{document}
\title[Hurwitz non-generation in type \(E_6\)]{Hurwitz non-generation of split groups of type \(E_6\) in characteristic seven}
\author{Li Haoye}
\date{}
\begin{abstract}
We prove that no finite simple split group \(E_6(7^f)\) is a quotient of the
\((2,3,7)\) triangle group. Normalizing the lifts of the involution and the
product leaves two possible nonidentity cubes for the lift of the element
of order three. For each cube separately we count geometric orbits of
pairs with a parabolic flag. An explicit subsystem construction accounts
for three orbits. A character sum, evaluated to constant order at the
prime seven along a sequence of extensions, shows that there are exactly
three. This excludes generation also when the normalized lift has order
nine.
\end{abstract}
\maketitle
\section{The question and the two central values}
Call an ordered pair \((a,b)\) in a finite group a \emph{relation pair}
if \(a,b,ab\) have respective orders \(2,3,7\). A relation pair is a
\emph{Hurwitz pair} in the ambient group precisely when it generates
that group. For a nontrivial quotient of
\(\Delta=\langle x,y\mid x^2=y^3=(xy)^7=1\rangle\), these orders are
automatic.
\begin{theorem}\label{thm:main}
For every positive integer \(f\), the finite simple split group
\(E_6(7^f)\) has no Hurwitz pair. Neither does its simply connected
cover.
\end{theorem}

Pierro's necessary conditions \cite[Theorem~1, \S3, Tables~4--5]{P}
reduce this problem to a small number of classes. There is a distinction
between the cube relations in the simple group and in the cover. We will
use the class data and the detailed tests in that work, keeping the
projective possibility \(3F\) explicit throughout, irrespective of the
introductory wording of \cite[\S3.2]{P}. Indeed the ordinary triangle
relations in the cover fail a fixed-space inequality. The simple quotient
still allows an element lifting to order nine, first over the field of
order \(343\). There are actual pairs of the required classes there.

The proof has two parts. First we classify the proper images up to
subfield descent using Craven's maximal subgroups \cite{Cr}. For one
fixed nonidentity cube, a subgroup of type \(A_1A_5\) supplies three
distinct geometric orbits. We attach a flag to the product in such a way
that the number of geometric orbits is finite and a Hurwitz pair over
\emph{any} field would force a fourth orbit.
Extending the field supplies a flag and preserves absolute
irreducibility on the minimal module. Generation is required only over
the original field. Second, we compute this
number by a rational count over extensions. In the character formula the
flag gives a Harish--Chandra restriction. Only three centralizer types
survive at constant order at seven, with contributions \(12,-9,0\).
The proof uses neither a generation result in another characteristic nor
a classification of the Hurwitz quotients of exceptional type.

\subsection{Which group is being counted?}
Work over \(k=\overline{\F}_7\). Let \(\bS\) be simply connected of type
\(E_6\), \(Z=Z(\bS)=\mu_3\), and \(\bD=\bS/Z\). Write \(F\) for the
split \(q\)-Frobenius, \(q=7^f\), and set
\[
 S=\bS^F,\qquad G=S/Z,\qquad D=\bD^F .
\]
The centre is rational. The exact sequence of fixed points and Lang's
theorem \cite[pp.~24--26]{DM} give
\[
 D/G\simeq H^1(F,Z)\simeq C_3,\qquad |D|=|S|=3|G|.
\]
The abelianization of \(\Delta\) is trivial: in an abelian image the
product has order dividing both six and seven, so the generators are
mutual inverses of coprime orders. Thus every relation pair in the
inner-diagonal group \(D\) lies in \(G\).

Given a relation pair \((a,b)\) in \(G\), without assuming generation,
lift \(a,ab\) to \(X,P\in S\) subject to
\(X^2=P^7=1\). Both lifts are unique, since raising to either power is
bijective on \(Z\). Put
\[
 Y=X^{-1}P,\qquad Y^3=u\in Z .
\]
A central translate of \(Y\) has the same cube but changes the normalized
product unless the translate is trivial. If the pair generates \(G\),
then \(S=\langle X,P\rangle Z\), whence \(S=\langle X,P\rangle\) by
perfectness. The converse is immediate. We will also use this
normalization over \(k\).

\subsection{Spectra}
Let \(M\) be the faithful minuscule module of highest weight
\(\varpi_1\) and dimension 27, and \(L\) the adjoint module of dimension
78. Identify \(Z\) with its scalars on \(M\). Write \(d_V(g)=\dim V^g\).
\begin{lemma}\label{lem:necessary}
For a relation pair generating \(G\), one has \(u\ne1\), \(3\mid f\), and
\[
 (d_L(X),d_L(Y),d_L(P))=(38,28,12),\qquad P\in E_6(a_3).
\]
On \(M\) the three cube roots of \(u\) occur with multiplicities
\(7,10,10\) in some order. We call the root of multiplicity seven the
distinguished eigenvalue.
\end{lemma}
\begin{proof}
Both modules remain absolutely irreducible on \(S\)
\cite[\S3]{P}. For \(g_1g_2g_3=1\), \(H=\langle g_1,g_2\rangle\),
Scott's inequality \cite[Theorem~1]{P} reads
\begin{equation}\label{eq:scott}
 \sum_i d_V(g_i)\le \dim V+\dim V^H+\dim(V^*)^H .
\end{equation}
The order-seven element \(P\) is unipotent, so \(d_L(P)\ge
\lceil 78/7\rceil=12\). The unipotent rows of \cite[Table~4]{P} give
equality only for \(E_6(a_3)\), and give \(d_M(P)\ge5\).

Here is a torus calculation keeping the central translates separate.
Number the diagram along \(1,3,4,5,6\), with node 2 attached to 4, and
let \(A\) be its Cartan matrix. Use fundamental-weight coordinates,
so the simple roots are the rows of \(A\). Closing one simple root and
\(\varpi_1\) under reflections gives respectively 72 roots and 27
weights. In simple-coroot coordinates \(r\), enumerate all 64 points
modulo two and all 2187 points modulo nine with \(Ar=0\bmod 3\).
Reflection \(i\) replaces \(r_i\) by \(r_i-(Ar)_i\). Count the roots
vanishing on \(r\) and add six to obtain \(d_L\); sort the weight values
to obtain the spectrum. Omitting central elements gives
\[
\begin{array}{c|c|l}
 &d_L&\text{orbit and spectrum data}\\ \hline
 X^2=1&38,46&\text{lengths }36,27;\ d_M=15,11\\
 Y^3=1&24,30,36& d_L=24:\ \text{length }240,\ \text{multiplicities }9,9,9\\
 Y^3=u\ne1&28,46& d_L=28:\ \text{three orbits of length }216
\end{array}
\]
For cube one the lengths including central points are
\(1,72,240,270,72,72,1,1\). For each other cube there are also
three orbits of length 27, giving \(729+2(3\cdot216+3\cdot27)=2187\).
In the length-216 orbits the distinguished eigenvalues are all different:
for instance \(r=(2,0,1,0,2,4)\) gives multiplicities \(10,7,10\)
at exponents \(2,5,8\) of a primitive ninth root.

Apply \eqref{eq:scott} on \(L\) to \(X,Y,P^{-1}\). Either entry 46
is impossible; for cube one only \(d_L(Y)=24\) could survive. In that
case \(15+9+5>27\) contradicts \eqref{eq:scott} on \(M\). The remaining
sum is \(38+28+12=78\). Frobenius fixes the distinguished eigenvalue,
of order nine. Since seven has order three modulo nine, \(3\mid f\).
\end{proof}

Henceforth \(q=343^m\). The classes in the quotient are \(2A\) and
\(3F\) in the terminology of \cite{P}. For each cube the three orbits
of \(Y\) project to one geometric class. On ordered pairs they
are distinguished by the eigenvalue recovered after normalizing both
\(X\) and \(P\). Inverting the second generator
reverses the cube and replaces the product by a conjugate of its inverse.
It preserves the generated group. It suffices to count one cube.
Semisimple centralizers upstairs are connected by Steinberg's
centralizer theorem (see \cite[Theorem~2.1]{Co}), since \(\bS\)
is simply connected.
A lift of a projective centralizer fixes \(X\) by its order, or \(Y\)
by the distinguished eigenvalue. Thus both centralizers downstairs are
connected as well. Their Weyl groups have types \(A_1A_5,A_4A_1\)
respectively (16 and 11 positive roots). Representatives are split over
\(\F_{343}\), and Lang's theorem gives one \(D\)-class for each chosen
geometric class of rational points.

\input{subsystem}
\input{flags}
\input{characters}
\input{orders}
\input{constants}
\appendix
\input{verification}

\input{references}
\end{document}

%% file: subsystem.tex
\section{Three geometric orbits from a subsystem}
The highest root in simple-root coordinates is
\[
 \theta=\alpha_1+2\alpha_2+2\alpha_3+3\alpha_4+2\alpha_5+\alpha_6 .
\]
Its fundamental-weight coordinates are \((0,1,0,0,0,0)\), so it is
orthogonal to the five-node chain. The corresponding split root groups
give a map \(\SL(B)\times\SL(V)\to\bS\) defined over \(\F_7\), with
\(B,V\) the natural modules of dimensions two and six. Choose \(V\)
using the reverse order on the chain. Pairing the weights above with
the six subsystem coroots gives
\begin{equation}\label{eq:sub}
 \begin{aligned}
 M&=\Lambda^2V\oplus (B\otimes V^*),\\
 L&=\mathfrak{sl}(B)\oplus\mathfrak{sl}(V)\oplus(B\otimes\Lambda^3V).
 \end{aligned}
\end{equation}
The two weight orbits on \(M\), of lengths 15 and 12, are minuscule
and separated by the central involution of the first factor. The 40
remaining roots outside the subsystem also form a minuscule orbit.
This proves the direct decompositions in characteristic seven. Central
scalars \(b,v\) act by \(v^2,b/v\) on the two summands of \(M\).
Consequently the kernel is generated by \((-I,-I)\), and
\((I,\omega I)\) acts by \(\omega^2 I_M\) for \(\omega^3=1\).

\begin{lemma}\label{lem:example}
Each of the three distinguished eigenvalues for either nonidentity
cube is attained over \(\F_{343}\) by a normalized pair with proper
projective image, product in \(E_6(a_3)\), and \(L^{\langle X,Y\rangle}=0\).
\end{lemma}
\begin{proof}
Use \(t^3=2\) in \(\F_{343}\); \(t\) has order nine. Set
\[
 X_2=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 Y_2=\begin{pmatrix}0&1\\-1&-1\end{pmatrix},\quad
 X_6=\begin{pmatrix}0&-I_3\\I_3&0\end{pmatrix},
\]
\[
 Y_6=\begin{pmatrix}t^4 I_3&R\\0&\diag(t^7,t^7,t)\end{pmatrix},
 \qquad R=\begin{pmatrix}0&71&1\\1&246&0\\122&224&103\end{pmatrix}_{\rm code}.
\]
The integer \(a+7b+49c\) encodes \(a+bt+ct^2\), with digits from zero
to six. Take the images \(X,Y\) of the two pairs of matrices.

Here are details for reproducing the small matrix tests. All four
determinants are one. We have \(X_j^2=-I\), \(Y_2^3=I\), \(Y_6^3=2I\);
each \(X_jY_j\) is a single unipotent block. Thus \(P^7=X^2=1\)
and \(Y^3=4I_M\), with exact projective orders \(2,3,7\).
Using minors and inverse transposes in \eqref{eq:sub}, \(d_M(X)=15\)
and the multiplicities of \(Y\) at exponents \(2,5,8\) are \(10,7,10\).
The ranks of \((P-I)^i\) on \(M\), \(0\le i\le7\), are
\[
 27,\ 22,\ 18,\ 14,\ 10,\ 6,\ 3,\ 0 .
\]
On \(B\otimes\Lambda^3V\) the fixed dimensions are \(20,14,6\), and
the vertical concatenation of \(X-I,Y-I\) has rank 40. The dimensions
of the generated unital associative algebras on
\(B,V,\Lambda^2V,B\otimes V^*\) are \(4,36,225,144\). For this test
start with the identity and right multiply each newly independent
matrix by the two generators until the span is closed. All four
algebras are full, so the modules are absolutely irreducible. In
particular neither traceless endomorphism summand has a common fixed
vector. Adding their fixed dimensions gives \(38,28,12\) on \(L\),
which identifies the product by \cite[Table~4]{P}.

The 15-dimensional summand of \(M\) is invariant, excluding generation.
Two successive seventh-power field maps supply the other distinguished
eigenvalues. For the inverse cube take \((-X_j,Y_j^{-1})\) in both
factors. The new product is conjugate to the inverse product, since
\(-X_j=X_j^{-1}\). Apply the field maps again.
\end{proof}

\section{Proper images and subfield descent}
\begin{lemma}\label{lem:proper}
Suppose \(a,b\in D\) are in the two specified semisimple classes, with
\(ab\) of order seven. The normalized pair is geometrically conjugate
either to a pair of Lemma~\ref{lem:example} or to a normalized pair generating
the simply connected group over a split subfield, possibly the whole
field. In particular, for every such pair
\begin{equation}\label{eq:common}
 L^{\langle X,Y\rangle}=0,\qquad P\in E_6(a_3).
\end{equation}
\end{lemma}
\begin{proof}
The group \(H=\langle X,P\rangle\) contains \(Z\) and is perfect:
the orders in the relation \(XY=P\) divide \(2,9,7\), pairwise coprime.
For a proper projective image apply \cite[Theorem~1.1, Tables~2, 9
and Appendix~A]{Cr} to the simple group itself, including the
corrections in \cite[items iii and iv]{Err}. In particular we retain
the split orthogonal cases. We spell out the reduction for \(q=7^{3m}\).

\begin{enumerate}
\item Table~2 has no entry at these fields. In Table~9 discard rows
maximal only in the presence of a graph automorphism. The 3-local row
requires a prime field. One torus normalizer has order prime to seven
(\(|W(E_6)|=51840\)); the other is soluble.
\item For a subfield subgroup, the extra soluble quotient has trivial
image. After geometric conjugation the corresponding Frobenius fixes
the lifts \(X,P\) by uniqueness, hence fixes \(Y^3\). A twisted
subfield Frobenius inverts \(Z\), impossible. A split subfield must
still contain the distinguished eigenvalue. Continue over the smaller
field; the exponent strictly decreases at each proper descent.
\item In the positive-dimensional cases apart from subfields, discard
the soluble outer quotients, including permutations of at most three
factors. The parabolic Levi derived types are \(D_5,A_5,A_1A_4,A_2^2A_1\).
The other relevant geometric derived types are
\(A_1A_5,A_2^3,D_4,F_4,C_4,A_2G_2,A_2\). This includes both toral
extensions of \(D_4\), all three rational forms of \(A_2^3\), and
the possible individual linear or unitary degree-three rows for even
\(m\). The congruence condition at seven for the separate \(G_2\)
row fails.
\end{enumerate}

Pull the resulting connected algebraic subgroup back to \(\bS\).
Its inverse image has identity component mapping onto it, with
the other components supplied by the centre. Perfectness puts \(H\)
in the identity component. Quotient first by the unipotent radical,
which preserves the element \(u\) of order three. The map to the torus
quotient of the reductive group is then trivial on the image of \(H\).
Removing the entire soluble radical at once would lose the central
information.

In the simply connected cover of this derived group lift \(X,P\)
to \(X',P'\). A preimage of a central element is central: its
commutator map takes a connected group into the finite kernel.
The kernel has order prime to seven, so normalize \(P'^7=1\) and
remove the 3-part of \(X'^2\) by central translation. With
\(Y'=X'^{-1}P'\), some simple factor must carry a nontrivial
3-part of \(Y'^3\). Only \(\SL_3\) and \(\SL_6\) are possible.
Parabolic Levi derived groups in \(\bS\) are already simply connected.
The centre of \(\SL_3\) has odd order. In the remaining case \(A_1A_5\),
\eqref{eq:sub} gives kernel the diagonal minus sign; \(Y'^3\) is
\((I,\omega I)\) up to that sign, where \(\omega^2 I_M=u\).
Changing both signs of \(X'\) chooses this representative without
altering \(X'^2\). On the factor carrying the 3-part we have
\[
 X'^2=\pm I,\qquad Y'^3=\omega I,\qquad X'Y'=P',\qquad P'^7=I .
\]

On any irreducible constituent of its natural module over \(k\), of
dimension \(d\), we have \(\det P'=1\). Hence \(\det Y'=(\det X')^{-1}\)
has order dividing four and its cube equals \(\omega^d\). This forces
\(3\mid d\) and both determinants to equal one. Use \eqref{eq:scott}
on the endomorphisms of this constituent, with upper bound \(d^2+2\).
Fixed dimensions are sums of squares of multiplicities or of Jordan
column lengths. For \(d=3\) the three distinct cube roots would have
product \(\omega\). Otherwise the sum is at least \(5+5+3>11\).
Thus the six-dimensional module must be irreducible. Three equal
multiplicities two violate the determinant condition as well. For
\(X'^2=I\) the negative multiplicity is even, giving at least
\(20+14+6>38\).

This leaves \(A_1A_5\) with both first matrices squaring to \(-I\).
Equality \(18+14+6=38\) forces multiplicities \(3,3\) for the first
matrix, a permutation of \(1,2,3\) for the second and a single block
for the product in dimension six. In dimension two a one-dimensional
constituent would equate the inverse of a primitive fourth root with
a cube root of one. Thus this factor is irreducible as well. The
first matrix has two distinct roots, the second the two primitive
cube roots, and the product one block.

If the exponents on \(V\) are \(i,i+3,i+6\), their multiplicities
satisfy \(6i+3m_1+6m_2=0\bmod9\), with indices starting at zero.
Applying \eqref{eq:sub} gives the complete list:
\[
\begin{array}{cccc}
 \text{exponents on }V & (m_0,m_1,m_2)&\text{exponents on }M&
 \text{distinguished exponent}\\\hline
 1,4,7&1,3,2&2,5,8&5\\
 1,4,7&3,2,1&2,5,8&8\\
 1,4,7&2,1,3&2,5,8&2\\
 2,5,8&2,3,1&1,4,7&4\\
 2,5,8&1,2,3&1,4,7&1\\
 2,5,8&3,1,2&1,4,7&7
\end{array}
\]
Lemma~\ref{lem:example} realizes all six rows. To prove simultaneous
conjugacy, compare two realizations on the space of homomorphisms,
using \(T\mapsto g_2Tg_1^{-1}\). Scalar relations cancel. The fixed
dimensions add up to \(38>36\) on the six-dimensional comparison and
\(6>4\) on the two-dimensional one. Inequality~\eqref{eq:scott}
forces a nonzero intertwiner in one direction, hence an isomorphism.
Over \(k\) rescale the conjugators to determinant one. This proves
geometric conjugacy without assuming rational lifts in the two factors.

At a full subfield endpoint \eqref{eq:common} follows from
Lemma~\ref{lem:necessary} and irreducibility of \(L\). At the other
endpoint it follows from Lemma~\ref{lem:example}. Both properties are
geometric.
\end{proof}

\begin{remark}
At \(q=343\) no proper split descent is possible. For one distinguished
eigenvalue the proper pairs form one geometric orbit on taking their
geometric conjugates. All rational points in the orbit still preserve
a proper subspace over \(k\). The two summands of \(M\) are inequivalent
and irreducible, so the centralizer acts by a scalar on each. It thus
centralizes the full-rank subsystem, including a maximal torus, and is
its centre of order \(2\cdot6/2=6\). A projective centralizer fixes the
normalized lifts, so the stabilizer in \(\bD\) has order two. Lang's
theorem gives two rational \(D\)-orbits, each of size \(|D|/2\).
This unflagged count sums over all rational product classes. It will
not be used as the mass of the flagged objects below.
\end{remark}

%% file: flags.tex
\section{A finite set of geometric orbits}\label{sec:flags}
Choose the standard parabolic \(\bQ=\bL_0\bU\) in \(\bD\) whose Levi
has simple roots \(2,3,5\). Write \(Q,L_0,U\) for their rational points.

\begin{lemma}\label{lem:flags}
Every element of \(\bU\) has seventh power one. For an element of
\(E_6(a_3)\) the set of flags \(g\bQ\) for which the element belongs
to \(g\bU g^{-1}\) is finite and nonempty over \(k\).
\end{lemma}
\begin{proof}
Take the cocharacter with weights \((1,-1)\) and
\((5,3,1,-1,-3,-5)\) in the two factors of \eqref{eq:sub}.
By triangularizing the two products in Lemma~\ref{lem:example}, the
product lies, up to conjugacy, in the positive-weight radical.
On \(L\) the zero weight has multiplicity 12 and weights
\(2,4,6,8,10\) have multiplicities \(12,9,6,4,2\).
The dominant diagram is \((2,0,0,2,0,2)\). Indeed, the six zero
roots form \(A_2\) or \(A_1^3\). All nonzero labels are positive
even integers and the highest root takes value ten. Since the sum
of its coefficients is eleven, the zero nodes account for at least
six. Two nodes give at most five; the only independent triple with
sum at least six is \(2,3,5\). Thus \(\dim\bL_0=12\), \(\dim\bU=33\).

The equivariant morphism
\[
 \bD\times^{\bQ}\bU\longrightarrow\bD,\qquad [g,v]\longmapsto gvg^{-1}
\]
has irreducible source of dimension \(33+33=66\). Its image contains
the orbit of our product. That orbit has dimension at least \(78-12=66\)
by the Lie centralizer calculation. Hence its dimension is 66 and it
is dense in the image. The closed condition on seventh powers holds
on the whole image. Fibres over the dense orbit are nonempty and
isomorphic and have dimension zero by the fibre dimension theorem.
They record precisely the indicated flags.
\end{proof}

Fix one nonidentity cube. Write \(\X,\Y\) for the two geometric
semisimple classes in \(\bD\) and put
\begin{equation}\label{eq:flags}
 \cT=\{(a,b,g\bQ):a\in\X,\ b\in\Y,\ ab\in g\bU g^{-1}\},
 \qquad N(q)=|\cT^F|/|D| .
\end{equation}
The cube of any lift of \(b\) is independent of the lift. The
distinguished eigenvalue of the normalized lift depends on the
pair, and \(\cT\) includes all three possibilities. A geometric
flag above a rational pair need not itself be rational.

\begin{lemma}\label{lem:geom}
The set \(\Omega=\bD(k)\backslash\cT(k)\) is finite. For some \(h>0\),
\(N(343^m)=|\Omega|\) whenever \(h\mid m\). We have \(|\Omega|\ge3\),
and a Hurwitz pair over any of the fields would imply
\(|\Omega|\ge4\).
\end{lemma}
\begin{proof}
Every geometric point is defined over a finite extension of
\(\F_{343}\). Its product has order seven by Lemma~\ref{lem:flags}
and the different orders of the factors. Thus \eqref{eq:common}
applies. First forget the flag and append the inverse product to
the pair. The three class dimensions sum to \(40+50+66=156\).
Both semisimple centralizers are smooth, and so is the product
centralizer: its dimension \(78-66=12\) equals its Lie dimension.
All three tangent spaces are therefore obtained by differentiating
conjugation. We need no separability assertion for the map forgetting
the flag.

In right-translated coordinates the image of the differential of
multiplication at \((g_1,g_2,g_3)=(a,b,(ab)^{-1})\) is
\[
 \sum_{i=1}^3 \operatorname{Ad}(g_1\cdots g_{i-1})
 (1-\operatorname{Ad}(g_i))L .
\]
The Killing form is nondegenerate since seven divides neither the
Cartan determinant three nor twice the dual Coxeter number 24.
Orthogonality to the first term forces invariance under \(g_1\).
Removing successive prefixes shows that the orthogonal complement
is exactly the common fixed space, zero by \eqref{eq:common}.
Thus the fibre over the identity is smooth of local dimension 78
at every point in question. The simultaneous stabilizer has zero
Lie algebra, so each orbit has dimension 78 and is open in the
fibre. Two such orbits cannot meet the same irreducible component.
Finite type gives finiteness, which survives adding flags by
Lemma~\ref{lem:flags}.

Each \(F\)-stable geometric orbit has a rational representative by
Lang's theorem. Let \(A\) be its finite stabilizer. Its translate by
\(g\) is rational precisely when \(g^{-1}F(g)\in A\). Right translation
by \(A\) induces twisted conjugation, left translation by \(D\)
preserves the value, and every value occurs by Lang surjectivity.
Thus the rational orbits inside it have total normalized mass
\[
 \sum_{[c]_F\subset A}|C_A(cF)|^{-1}
 =\sum_{[c]_F\subset A}|[c]_F|/|A|=1 .
\]
Other geometric orbits give no rational points. The chosen classes
and the parabolic are defined over the initial field. For \(F_0\)
the \(343\)-power map we have
\[
 N(343^m)=|\operatorname{Fix}(F_0^m\mid\Omega)|.
\]
Take \(h\) to be the order of this permutation. The mass calculation
is on flagged objects; a stabilizer of a pair can still act on the
flags over it.

The three pairs in Lemma~\ref{lem:example} with the chosen cube are
geometrically distinct by the uniqueness of \(X,P\), and each admits
a flag. Any Hurwitz pair, after inversion of the second generator
if needed, also admits a flag. Its action upstairs on \(M\) remains
irreducible over \(k\), unlike the three subsystem pairs. There is
no requirement that it generate over a larger field.
\end{proof}

%% file: characters.tex
\section{The character sum for the flag count}\label{sec:chars}
Choose rational torus representatives \(x,y\) for \(\X,\Y\). Put
\(C_x=C_D(x), C_y=C_D(y)\). For an ordinary irreducible character
\(\chi\) of \(D\), write \(d_\chi\) for the dimension of the
\(U\)-invariants. The rational flags are \(D/Q\) since \(\bQ\) is
connected. Fix a flag. For product \(v\in U\) the class multiplication
formula has prefactor \(|D|/(|C_x||C_y|)\) and character factors
\(\chi(x)\chi(y)\chi(v^{-1})/\chi(1)\). Summing the last numerator
factor over \(U\) gives \(|U|d_\chi\). Multiply by \(|D:Q|\) and
normalize as in \eqref{eq:flags}. This counts a product as many
times as it has rational flags:
\begin{equation}\label{eq:count}
 N(q)=\frac{|D|}{|C_x||C_y||L_0|}
 \sum_{\chi\in\Irr(D)}\frac{\chi(x)\chi(y)d_\chi}{\chi(1)} .
\end{equation}
Fix an extension of the seven-adic valuation to the algebraic numbers.
Write \(O_7(q^j)\) for any quantity of valuation at least \(jv_7(q)\).
All four groups are split of rank six, so the signs of the constant
terms of the prime-to-seven order factors cancel. Counting positive
roots gives
\begin{equation}\label{eq:pref}
 \frac{|D|}{|C_x||C_y||L_0|}=q^{36-16-11-3}(1+O_7(q))
 =q^6(1+O_7(q)).
\end{equation}

\subsection{Rational series and the character-theoretic inputs}
Let \(W=W(E_6)\), with complex reflection space \(V_W\). Write
\(X_T,Y_T\) for the character and cocharacter lattices of a split
maximal torus of \(\bD\). Identify prime-to-seven roots of unity
compatibly with \((\mathbb Q/\mathbb Z)_{7'}\). The dual group is
simply connected. Take the semisimple parameter \(s\) in its torus,
written in \(X_T\otimes(\mathbb Q/\mathbb Z)_{7'}\). Its connected
centralizer has root system \(\Psi\) and Weyl group \(W_s=W(\Psi)\).
Put
\[
 \mathcal V_s=\{v\in W:qv^{-1}s=s\}.
\]
Our torus convention takes \(qv\) on cocharacters and hence \(qv^{-1}\)
on the paired lattice. A rational series corresponds to a \(W\)-orbit
of parameters with \(\mathcal V_s\ne\varnothing\). This coset has size
\(|W_s|\). Denote the Deligne--Lusztig characters by \(R_{v,s}\) and
put \(c_\chi(v)=\langle\chi,R_{v,s}\rangle\) for \(\chi\) in the
series. We record the precise facts about these coefficients needed
below.

\begin{enumerate}
\item Torus orthogonality and the character and semisimple-part
formulas are used in the form of \cite[14.6, 14.9, 14.13]{DM}.
The span of torus inductions is the uniform space. An indicator
of a semisimple class is obtained from the indicator prescribing
the semisimple part by multiplying by the Steinberg character and
dividing by its nonzero value on the class. Thus it is uniform,
and semisimple values are determined by the uniform projection.
The regular character is uniform as well
\cite[15.9--15.14]{DM}.

\item For connected centre, Jordan decomposition attaches to
\(\chi\) a unipotent character of the dual centralizer, with degree
changed by a prime-to-seven index. If \(a\) is the lowest exponent
of its degree polynomial, then
\begin{equation}\label{eq:degree}
 v_7(\chi(1))=a v_7(q).
\end{equation}
Indeed for the special Weyl character \(E_0\) of the family the
degree has form \(\pm q^{a_{E_0}} N/n_\chi\), with \(N\equiv1\bmod q\)
and the prime divisors of \(n_\chi\) bad primes only
\cite[4.23, 4.26.3]{Lu}. Seven is good in all the types here.
See also \cite[Theorems~11--12]{BK} and \cite[p.~7]{GH}; we do
not invoke the large-characteristic hypothesis of Proposition~4.3
of the latter paper.

\item In the expansion of \(c_\chi\) in extended Weyl characters on
\(\mathcal V_s\), every constituent \(\varphi\in\Irr(W_s)\) belongs
to the corresponding family, and
\[
 a_\varphi=a\le b_\varphi ,
\]
where \(b_\varphi\) is the degree of first occurrence in the symmetric
algebra of the reflection representation. For factors permuted by
Frobenius use tensor extensions, adding the degrees of the factors.
In particular we do not identify an arbitrary character with one
Weyl character.
\end{enumerate}

For clarity, choose the shortest representative \(v_1\) preserving the
positive system of the centralizer. The centre of \(\bD\) is trivial,
the dual centralizer connected and the endomorphism an ordinary field
Frobenius. The hypotheses in \cite[\S\S2.2.19--20]{He} thus apply.
In the notation of \cite[Theorem~2.2.21, (2.2.21.2)]{He}, the scalar
product of \(\chi\) with the almost character for an extension
\(\widetilde\varphi\) is
\[
 (-1)^{\ell(v_1)}\Delta(x_\chi)\{x_\chi,x_{\widetilde\varphi}\}.
\]
This is the family pairing of \cite[4.23]{Lu}, block diagonal on
stable families \cite[\S2.2.12]{He}. Taking one extension for each
stable character, the coset scalar products giving the expansion
coefficients are these same scalar products, up to conjugation for
the inverse convention; see \cite[15.13--15.14]{DM}. A change of
extension introduces only a root of unity. This gives family support
first; constancy of \(a\) in a family and
\(a_\varphi\le d_\varphi\le b_\varphi\) in \cite[Lemma~2.1]{GH}
then give the bound. See also \cite[Ch.~4]{GM}. The expansion
coefficients are seven-integral since the integer \(c_\chi(v)\)
is averaged against traces of finite-order matrices with denominator
\(|W_s|\) dividing \(51840\). For split singleton families the single
row has sign determined by positivity of the degree. In particular
the split Steinberg label gives \(c_\chi(v)=\det v\).

\subsection{Two averages on the same coset}
For \(t_0=x,y\), let \(\Omega_{t_0}=Wt_0\) in the original adjoint
torus. Its points have order dividing six and are defined over the
prime field; this assertion concerns the adjoint torus, not the
order-nine lifts. Write \(P_{t_0}(q)=\prod_d(1-q^d)\) for the
fundamental degrees of the centralizer, including one degree one per
central torus dimension. Define \(P_0(q)\) likewise for \(\bL_0\),
and set \(W_0=W(\bL_0)\). Then
\begin{align}
 \chi(t_0)&=\frac1{|W_s|}\sum_{v\in\mathcal V_s}
 c_\chi(v)\frac{P_{t_0}(q)}{\det(1-qv)}
 \sum_{\substack{z\in\Omega_{t_0}\\vz=z}}\theta_{v,s}(z),
 \label{eq:value}\\
 d_\chi&=\frac1{|W_s|}\sum_{v\in\mathcal V_s}
 c_\chi(v)\frac{P_0(q)}{\det(1-qv)}\,|(W/W_0)^v|.
 \label{eq:flagavg}
\end{align}
For \eqref{eq:value}, apply uniform projection. Torus orthogonality
weights a rational torus pair by the reciprocal of its Weyl
automorphism group order. After transporting the parameter to \(s\),
this is the length of its \(W_s\)-conjugacy orbit on \(\mathcal V_s\)
divided by \(|W_s|\). Since the centralizer is connected, each torus
intersection point occurs once. The ratio of the signed prime-to-seven
centralizer order to the torus order \(\det(q-v)\) reduces to the
displayed determinant quotient. With rational representatives the
torus character is
\begin{equation}\label{eq:phase}
 \theta_{v,s}(z)=\exp\bigl(2\pi i\langle(qv^{-1}-1)s,z\rangle\bigr).
\end{equation}
It is well defined since \((qv^{-1}-1)s\in X_T\) and
\((qv-1)z\in Y_T\). The opposite character convention inverts all
phases simultaneously.

For \eqref{eq:flagavg} use
\(\Ind_U^D1=R_{L_0}^D(\operatorname{reg}_{L_0})\), parabolic
induction of the regular character. Expand it on tori of the Levi
and use transitivity. The virtual degrees give the determinant
quotient. For \(w\in W_0\) retaining just the selected series
restricts the torus parameters to \(aW_s\) with
\(a^{-1}wa\in\mathcal V_s\). Replacing cosets by elements gives
\[
 d_\chi=\frac{P_0(q)}{|W_0||W_s|}
 \sum_{w\in W_0}\ \sum_{\substack{a\in W\\a^{-1}wa\in\mathcal V_s}}
 \frac{c_\chi(a^{-1}wa)}{\det(1-qw)}.
\]
At fixed \(v=a^{-1}wa\), the condition \(ava^{-1}\in W_0\) says
that \(v\) fixes \(a^{-1}W_0\). This gives \(|W_0|\cdot|(W/W_0)^v|\)
choices of \(a\), as claimed. There are \(51840/8=6480\) cosets;
the 540 distinct conjugate root systems alone would undercount.

\subsection{Intersection reflection groups}
Fix a position \(z\) in either average. Write \(\Phi_z\) for its
centralizer root system or the corresponding Levi root system for a
flag position. The admissible \(v\) fixing \(z\), if any, form
\(Kv_0\), where
\[
 K=W_s\cap W_z,\qquad J=W(\Psi\cap\Phi_z)\triangleleft K .
\]
They normalize \(J\). On each \(Jv_1\) the phase is constant: a
common root reflection changes the rational representative of \(s\)
by an integral multiple of a common root, pairing integrally with
\(v_1z=z\). There is no phase for a flag. Replacing \(J\) by \(K\)
in this assertion is not justified in general.

The coefficient of \(q^j\) in \(1/\det(1-qv)\) is the trace on
\(\operatorname{Sym}^j V_W\). Multiplying by the extended character
and averaging over \(Jv_1\) takes the trace of \(v_1\) on the
\(J\)-fixed part of the tensor product. Thus the order is at least
\[
 b_J(\varphi)=\min\{j\ge0:
 (\varphi\otimes\operatorname{Sym}^jV_W)^J\ne0\}.
\]
This lower bound also works for twists and permutations of factors.
For \(d_\chi\ne0\) some representative is conjugate into the elementary
abelian 2-group \(W_0\), so the induced diagram action has order at
most two. No triality table is needed.

Minimizing over positions and permitted constituents for each of the
three factors gives lower bounds \(b_x,b_y,b_0\), measured in units of
\(v_7(q)\). By \eqref{eq:pref} and \eqref{eq:degree}, the contribution
is \(O_7(q)\) whenever
\begin{equation}\label{eq:delta}
 \delta=6+b_x+b_y+b_0-a>0 .
\end{equation}
Even if the number of parameters varies with the field, a finite sum
at each field preserves this bound by the ultrametric inequality.

%% file: orders.tex
\section{Orders from the Weyl groups}\label{sec:orders}
Move a dual torus point into the closed fundamental alcove. The zero
nodes of the extended diagram generate its centralizer roots. The
diagram has three arms of length two. Deletion of a node of mark one,
two or three gives respectively \(E_6,A_1A_5,A_2^3\); further deletions
give all the required subdiagrams. Apart from the full diagram and
products of type \(A\), we need only \(D_4,D_5\). An empty root system
has \(a=0\).

\subsection{Products of symmetric groups}
On an \(A_{r-1}\) factor the label is a partition of \(r\), and its
\(a\)-value is \(\sum_c\binom c2\) over column heights \(c\).
In natural coordinates on the chain the positions of \(x\) and \(y\)
divide the letters into at most two and three parts: the ratios of
the diagonal entries have the corresponding orders. The intersection
reflection groups are the Young subgroups on these parts. The
contributions of a column of height \(c\) to the two order bounds are
at least
\[
 f_j(c)=\min_{\substack{n_1+\cdots+n_j=c\\n_i\ge0}}
 \sum_{i=1}^j\binom{n_i}{2},\qquad j=2,3.
\]
Indeed the Specht module embeds in the module induced from the column
sign representation. Restriction to the Young subgroup, by double
cosets, requires the sign on each intersection of a column with a part.
A polynomial alternating on a block is divisible by its Vandermonde
product. These degrees add across blocks and factors. Balancing the
part sizes gives the displayed minimum.

For \(c=1,\ldots,6\) the values of
\(\binom c2-f_2(c)-f_3(c)\) are \(0,1,2,3,4,6\).
The last bound improves to five. A five-node chain in the extended
diagram consists of the middle node and two full arms. The outer
node of the remaining arm completes it to a full-rank \(A_1A_5\).
The fixed torus point thus lifts into the covering product in
\eqref{eq:sub}. Adjusting the diagonal sign makes the cube on \(V\)
equal to \(\omega I\) with \(\omega\ne1\) of order three. Multiplicities
\(2,2,2\) would give determinant \(\omega^2\ne1\). This raises the
bound for \(f_3(6)\) from three to four in this application.

Thus each column contributes at most \(c-1\) to the difference, and
each factor at most its rank, with equality requiring a single column.
Reaching six requires full rank and the sign label in every factor.
For \(A_2^3\) it also requires three distinct eigenvalues on each of
the three natural modules. In the \(\SL_3^3\) cover the determinant
on each would equal its cube scalar, forcing all cube scalars to be
one, impossible. Only the sign of \(A_1A_5\) remains.

\subsection{The full group and type \texorpdfstring{\(D\)}{D}}
For a reflection subgroup \(J\) use the first nonzero term of
\begin{equation}\label{eq:mol}
 \mathcal M_{J,\varphi}(T)=\frac1{|J|}\sum_{w\in J}
 \frac{\varphi(w)}{\det(1-Tw)} .
\end{equation}
For the full group take \(J=W_x,W_y,W_0\), of orders \(1440,240,8\).
Generators are respectively the reflections for \(\theta\) and the
five-node chain, the nodes \(1,2,4,5,6\), and the nodes \(2,3,5\).
For \(D_5\) take \(1,2,3,4,5\); for \(D_4\) take \(2,3,4,5\).
Intersect with every conjugate position of each of the three root
systems and generate \(J\) by the common root reflections. There are
\(36,216,540\) distinct root systems respectively. Here we take only a
minimum, so repeated flag systems may be merged.

Here is an exact procedure for the ordinary character tables. Compute
permutations on the 27 weights. Closure under the indicated generators
gives orders \(51840,1920,192\), with \(25,18,13\) classes respectively.
For representatives \(w_i\in C_i\) form
\[
 (B_k)_{ij}=|\{g\in C_k:w_i g\in C_j\}|.
\]
Take the common eigenlines, normalizing columns \(r\) by the
class-weighted orthogonality relations and \(r(1)>0\), and check
\[
 r(1)B_k r=|C_k|r(w_k)r .
\]
Central class sums separate the irreducibles, so a complete orthonormal
set with these properties suffices. For the traces of symmetric powers
use
\begin{equation}\label{eq:newton}
 h_0(w)=1,\qquad jh_j(w)=\sum_{i=1}^j\operatorname{tr}_{V_W}(w^i)h_{j-i}(w).
\end{equation}
It suffices to go up to degree 36: the coinvariant algebra contains
every irreducible and ends at the number of positive roots. These
integer averages give the bounds below. Actual \(a\)-values and
singleton families in \(E_6\) are a separate input from the unipotent
character data in \cite{Chev}; the ordinary Weyl table alone does not
supply them.

For each actual \(a\ge6\) in the full group, relax to all rows with
\(b_\varphi\ge a\) and minimize separately. Values below six already
give positive \eqref{eq:delta}. In particular 16 is not an actual
\(a\)-value.
\[
\begin{array}{c|rrrrrrrrrr}
 a&6&7&10&11&12&13&15&20&25&36\\\hline
 b_x&2&2&4&4&4&5&6&8&11&16\\
 b_y&1&1&2&2&3&3&4&5&7&11\\
 b_0&0&0&0&0&0&0&0&1&2&3\\
 \delta&3&2&2&1&1&1&1&0&1&0
\end{array}
\]
For type \(D\) use all jumps \(r\ge6\) of \(b_\varphi\). For any
\(a\) take the least \(r\ge a\) in this list. Minimizing over
\(b_\varphi\ge r\) and subtracting \(r\) instead of \(a\) only weakens
the bound.
\[
\begin{array}{c|c|l|c}
 \Psi&r&(b_x,b_y,b_0)&6+b_x+b_y+b_0-r\\\hline
 D_4&6,7,12&(2,1,0),(3,1,0),(4,3,0)&3,3,1\\
 D_5&6,7,8,10&(2,1,0),(2,1,0),(2,1,0),(4,2,0)&3,2,1,2\\
 D_5&12,13,20&(4,3,0),(5,3,0),(8,5,1)&1,1,0
\end{array}
\]
There are no negative differences. Type \(D\) leaves only the
\(D_5\) sign. For the full group the two remaining values \(20,36\)
each have one unipotent label in a singleton family.

%% file: constants.tex
\section{Three constant-term calculations}\label{sec:constant}
\subsection{The full root system contributes twelve}
First take \(s=1\) (the identity of the dual torus). Reverse the order
of summation over positions and Weyl elements in
\eqref{eq:value}--\eqref{eq:flagavg}. Each set of positions is a
single orbit. Its size changes the factor \(1/|W|\) to the reciprocal
order of the stabilizer. Each \(P\)-polynomial has constant term one.
The first terms in \eqref{eq:mol}, as pairs (degree, coefficient), are
\[
\begin{array}{l|cccc}
 \varphi&W&W_x&W_y&W_0\\\hline
 \det &(36,1)&(16,1)&(11,1)&(3,1)\\
 \det\otimes(\operatorname{Sym}^2 V_W-1)&(20,1)&(8,1)&(5,1)&(1,3)
\end{array}
\]
The second character has norm one and degree 20, verifiable directly
from the trace on the symmetric square. The first column computes the
leading term in the degree, by applying the semisimple formula at the
identity. Both signs are positive. Each central parameter therefore
contributes \(1+3=4\) at constant order. The three dual central
parameters differ by linear characters of \(D/G\), trivial on \(x,y\)
and \(U\). This gives \(3\cdot4=12\).

\subsection{The \texorpdfstring{\(D_5\)}{D5} Levi contributes minus nine}
The Weyl group of the dual Levi is
\(\operatorname{Stab}_W(\varpi_1)\). A normalizing element preserves
the fixed line. Since the two end weights are dual to one another,
\(-\varpi_1\notin W\varpi_1\), so this element fixes \(\varpi_1\).
There is no additional factor of two and no nonsplit twist.

In the cocharacter lattice of the dual group, the root lattice of
the original adjoint group, the parameter line has primitive generator
\[
 \lambda=3\varpi_1=4\alpha_1+3\alpha_2+5\alpha_3+
 6\alpha_4+4\alpha_5+2\alpha_6 .
\]
The vector \((4,3,5,6,4,2)\) is in simple-root coordinates. Multiplying
by the Cartan matrix gives \((3,0,0,0,0,0)\) in fundamental weights.
In dual torus coordinates given by the six fundamental weights, the
maximal minors of the five simple-root equations after deleting the
first row have these same six absolute values. Their gcd is one, so
the common kernel is connected. Each positive root outside the Levi
takes the third power on the line, since its first simple-root
coefficient is one. The parameters are therefore
\[
 s=\frac{j\lambda}{q-1},\qquad 0\le j<q-1,\qquad
 j\notin\{0,(q-1)/3,2(q-1)/3\}.
\]
The omitted points give the full root system.

For the sign label the first alternating polynomial of \(J\) is,
up to scalar, the product of its positive roots. Here \(K=J\):
inside the reflection group of a position we are fixing a vector,
whose stabilizer is generated by the reflections orthogonal to it.
Each double coset attaining the minimum thus gives leading coefficient
one before the phase. Interchanging the two sides of the double cosets
amounts to letting \(W_x,W_y,W_0\) act on \(W\varpi_1\). The result is
\[
\begin{array}{c|ccc}
 &\text{least positive-root count}&\text{orbit lengths at minimum}
 &\text{weight on the lift}\\\hline
 x&8&15&1\\
 y&5&10&\text{cube }u\\
 \text{flag}&1&4,4,4&\text{no phase}
\end{array}
\]

Here is a direct check. In \eqref{eq:sub} the weights are the fifteen
unordered pairs of six letters and the twelve single letters in two
colours. For \(x\) allow all permutations and the colour swap; for
\(y\) fix one letter and allow the colour swap and all permutations of
the other five. For the flag take two disjoint letter transpositions
and the colour swap. These computations can be made in separate
conjugate positions. For \(x\), the (orbit size, positive-root count)
pairs are \((15,8),(12,10)\): a pair is stabilized by swapping its
letters, permuting the other four and interchanging the colours, giving
\(1+6+1=8\). For \(y\) they are
\((10,5),(5,7),(10,6),(2,10)\), the first coming from pairs inside
the five moving letters. For the flag there is no orbit with count
zero. A coloured letter with count one belongs to one of the two
swappable pairs, yielding two orbits of length four. An unordered pair
with count one takes a letter from each swappable pair, giving the
third such orbit.

The fifteen weights at \(x\) are the positive ones. The cube of every
weight value at \(y\) is \(u\). The degree is the Steinberg degree of
the Levi times a prime-to-seven index with constant one. If \(u\)
corresponds to \(\zeta\ne1\) in the complex cube roots of unity, then
\eqref{eq:phase} with \(\lambda=3\varpi_1\) gives product of leading
phases \(\zeta^j\). The complete sum vanishes, and each of the three
excluded terms is one since \(9\mid q-1\). Including the three flag
orbits gives
\[
 3\left(\sum_{j=0}^{q-2}\zeta^j-3\right)=-9 .
\]

\subsection{Cancellation for the involution centralizer}
The remaining label is Steinberg for \(\Psi=A_1A_5\). By the extended
diagram the parameters are \(s=\theta/2\) and its two central
translates, all split. These translates again have no effect. With
root lengths squared two, the 36 positions of \(x\) are \(\beta/2\)
indexed by root pairs \(\pm\beta\). The three lower bounds on
positive-root counts are \(6,4,0\) and \(a=16\). It suffices to show
that the degree-six term at \(x\) vanishes.

Precisely the twenty root pairs with \(|(\theta,\beta)|=1\) have six
common positive roots. They form one \(W_s\)-orbit, represented by
\(\beta=\alpha_2\) with inner product one. Now \(J=W(A_2^2)\) has
order 36, whereas
\[
 K=\operatorname{Stab}_{W_s}(\beta/2),\qquad |K|=1440/20=72 .
\]
One coset fixes both oriented roots and the other reverses both.
The degree-six alternating line for \(J\) is spanned by the product
of the six common positive roots. For the reversal choose the
order-preserving interchange of the two triples of letters in the
six-dimensional coordinates together with reflection in the
independent rank-one factor. The three transpositions and one
reflection give determinant \(+1\). The interchange preserves the
product of the two alternating polynomials. Multiplication by an
element of \(J\) changes the two signs together. Thus the two
coefficients, including the Weyl sign, are equal. Equivalently,
summing \(\det(w)h_j(w)\) on each half for \(0\le j\le6\) gives
\((0,0,0,0,0,0,36)\) on each.

For a direct verification, let
\[
 A(T)=\sum_{\pi\in S_3}
 \frac{\sgn(\pi)}{\prod_{c\text{ cycle of }\pi}(1-T^{|c|})}
 =\frac{6T^3}{(1-T)(1-T^2)(1-T^3)} .
\]
In the preserving half the trivial line removed from the permutation
module on six letters is replaced by the fixed rank-one direction.
The signed trace series is \(A(T)^2\). In the reversing half, every
permutation of the first triple occurs in six ways as the restriction
of the square, with its cycle lengths doubled in the original
permutation. The sign of block exchange cancels that of the
rank-one reflection. Replacing the trivial line by a line of
eigenvalue \(-1\) gives \(6(1-T)A(T^2)/(1+T)\). Both series start
with \(36T^6\).

The phases in \eqref{eq:phase} on these halves are respectively
\[
 \exp(2\pi i(q-1)/4),\qquad \exp(-2\pi i(q+1)/4).
\]
Their ratio is \((-1)^q=-1\), giving exact cancellation. Replacing
the intersection stabilizer by the common reflection group would
have lost the second term.

\section{Conclusion}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Combining \eqref{eq:count}, \eqref{eq:pref}, the positive gaps and
the three constant terms gives
\[
 N(343^m)=12-9+0+O_7(343^m)=3+O_7(343^m).
\]
Let \(h\) be as in Lemma~\ref{lem:geom}. On putting \(m=hj\) we obtain
\(v_7(|\Omega|-3)\ge3hj\) for every positive integer \(j\).
A fixed nonzero integer cannot satisfy these inequalities. Hence
\(|\Omega|=3\). The three subsystem pairs account for at least one
flagged geometric orbit each, leaving none for a Hurwitz pair.
Inversion exchanges the two cubes, and Lemma~\ref{lem:necessary}
excluded every other possibility. A Hurwitz pair in the cover
would project to one in the simple group.
\end{proof}

This argument uses no assertion that a geometric class of elements
of order seven is a single rational class, or that each product has
a unique flag. The orbit calculation applies to the selected
necessary classes in split type in characteristic seven.

%% file: verification.tex
\section{Reconstruction of the finite computations}\label{sec:verify}
The ordinary character calculation in Section~\ref{sec:orders} gives
the following intermediate table. The first two columns are the
Weyl dimension \(d\) and first occurrence \(b\) for the full group.
The last three columns give the degree and coefficient of the first
nonzero term of \eqref{eq:mol}. They are independent of the indexing
of the character table.
\[
\begin{array}{rr|rrr}
 d&b&W_x&W_y&W_0\\\hline
 1&0&(0,1)&(0,1)&(0,1)\\
 6&1&(1,2)&(0,1)&(0,3)\\
 20&2&(0,1)&(0,2)&(0,8)\\
 30&3&(1,2)&(0,1)&(0,8)\\
 64&4&(1,1)&(0,1)&(0,14)\\
 15&4&(0,1)&(0,1)&(0,5)\\
 15&5&(2,1)&(1,2)&(0,3)\\
 60&5&(1,1)&(0,1)&(0,13)\\
 24&6&(2,1)&(1,1)&(0,5)\\
 81&6&(2,2)&(1,3)&(0,12)\\
 80&7&(3,3)&(1,1)&(0,10)\\
 60&8&(2,1)&(1,1)&(0,9)\\
 90&8&(3,2)&(1,1)&(0,9)\\
 10&9&(3,1)&(2,1)&(0,2)\\
 20&10&(4,1)&(2,1)&(0,1)\\
 81&10&(4,2)&(2,2)&(0,6)\\
 60&11&(4,1)&(2,1)&(0,5)\\
 24&12&(4,1)&(3,2)&(0,1)\\
 64&13&(5,1)&(3,2)&(0,2)\\
 30&15&(7,3)&(4,2)&(0,1)\\
 15&16&(6,1)&(4,1)&(0,1)\\
 15&17&(7,1)&(4,1)&(1,3)\\
 20&20&(8,1)&(5,1)&(1,3)\\
 6&25&(11,1)&(7,1)&(2,3)\\
 1&36&(16,1)&(11,1)&(3,1)\\
\end{array}
\]
For example, at threshold 20 the minima on the final three rows
are \(8,5,1\), giving zero in \eqref{eq:delta}. At threshold 15 the
minima are \(6,4,0\), which suffice for exclusion even though they
come from different rows. Separate minima need not be attained on
the same character.

For a column, start at the identity and close by right multiplication
by the specified reflections. For each element take the character
value on its ambient class, always computing the symmetric-power
trace on the original six-dimensional space. Sum the products from
\eqref{eq:newton}, divide by the subgroup order and record the first
nonzero term. The check includes all class equations and orthogonality
in Section~\ref{sec:orders}, as well as the 25 rows and sum of degree
squares 51840. In type \(D\) form the class algebra for that group
itself. Take minima only after including all the intersection systems.

For reproducibility the additional unipotent input, in the ordering
of \cite{Chev}, is the sequence of \(a\)-values
\[
\begin{aligned}
 &0,36,7,1,25,7,3,15,3,15,2,20,6,12,3,\\
 &15,7,7,7,5,11,4,13,6,10,3,15,7,7,7.
\end{aligned}
\]
The entries at indices 2 and 12, starting at one, are singleton families
in the principal series. The first 25 indices correspond to the Weyl
labels. The two critical characters are also identified by dimension
and first occurrence in the table above.

For Lemma~\ref{lem:example} decode each entry into three digits and
multiply by convolution with \(t^3=2\). Use Kronecker products for
tensor products and minor matrices for exterior powers. The successive
rank losses of \(P-I\) on \(M\) give column lengths \(5,4,4,4,4,3,3\)
of total 27. This test certifies the individual example. The passage to
arbitrary fields uses Section~\ref{sec:flags} and the valuation argument.

\section*{Computational data}
The matrix entries, root systems, character inputs and reconstruction
rules are given above. A separate computational supplement contains
scripts for the finite checks. The classification and character-theoretic
theorems cited here are inputs to the proof, not consequences of the
scripts.
\section*{AI assistance}
OpenAI Codex assisted with mathematical exploration, proof development,
code, checks, and preparation of the English text.